\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\OR}{\mathrm{OR}}
\newcommand{\SAT}{\mathsf{PSAT}}
\newcommand{\PCSP}{\mathrm{PCSP}}
\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\{0,1\}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\zero}{\mathbf{0}}
\newcommand{\blp}{\textup{BLP}+\textup{AIP}}
\newcommand{\Maj}{\mathrm{Maj}}
\newcommand{\Par}{\mathrm{Par}}
\newcommand{\AT}{\mathrm{AT}}
\title{Promise-SAT beyond the Five Families:\\ A Sharp Six-Tuple Threshold}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Six is the smallest number of accepting tuples in a Boolean Promise-SAT
predicate for which the combined basic LP and affine IP algorithm
($\blp$) succeeds beyond the five polymorphism families of Austrin,
H{\aa}stad and Martinsson. We allow negated literals and constants.
The example has the edges of $K_5$ as its ten positions and accepts the
five vertex stars and the full edge set. A zero-sum property of its affine
span over $\F_3$ gives both a polynomial-time search algorithm and a family
of symmetric polymorphisms. For the matching lower bound we prove a
projection theorem at arbitrary clause arity. With at most five accepting
tuples, an easy projection onto at most five positions witnesses an AHM
family, or else $\blp$ fails and the problem is NP-hard. The proof reduces
the long clauses to five finite digraph obstructions. The same obstruction
method, together with the unate and cyclic hardness results of Brakensiek,
Guruswami, Kozik and Ren, completes the five-ary classification: all 189
cases left open by Austrin, H{\aa}stad and Martinsson are NP-hard.
\end{abstract}

\section{Introduction}

In Promise-SAT a strong assignment must realize one of a prescribed set
of patterns in each clause. A weak assignment only has to make at least
one literal true in each clause. Austrin, H{\aa}stad and Martinsson
(AHM)~\cite{AHM} found that five families of Boolean operations explained
every application of the combined basic LP and affine IP algorithm
($\blp$) in their classification. They asked whether a Promise-SAT
predicate could admit the symmetries required by $\blp$ while escaping
all five families~\cite[Section 8]{AHM}. We give an example and determine
the minimum number of strong patterns it takes.

Fix a nonempty $A\subseteq\OR_k=\bits^k\setminus\{0^k\}$.
Write $\SAT(A)$ for the decision problem whose YES instances admit an
assignment under which every clause has its tuple of literal values in $A$,
and whose NO instances admit no assignment satisfying all the disjunctions.
Literals can be negated, repeated, or fixed to $0$ or $1$. In AHM's notation this is
$\mathrm{fiPCSP}(A,\OR_k)$. The search problem asks for a weak assignment
on a strong YES instance.

For the example, index the positions of a clause by the ten edges of
$K_5$. An allowed pattern makes exactly the edges incident to one vertex
true, or it makes every edge true. Here are its six accepting tuples,
with the edges in lexicographic order.
\[
\begin{array}{c@{\quad}*{10}{c}}
 &12&13&14&15&23&24&25&34&35&45\\ \hline
 1&1&1&1&1&0&0&0&0&0&0\\
 2&1&0&0&0&1&1&1&0&0&0\\
 3&0&1&0&0&1&0&0&1&1&0\\
 4&0&0&1&0&0&1&0&1&0&1\\
 5&0&0&0&1&0&0&1&0&1&1\\
 *&1&1&1&1&1&1&1&1&1&1
\end{array}
\]
The reason to use the complete graph comes from arithmetic. In any affine combination over
$\F_3$, three of the five coefficients on the stars sum to zero. The two
remaining vertices determine an edge whose literal takes value one.
Solving a single linear system gives this property simultaneously in every
clause, even when a variable occurs on different edges with opposite signs.

\begin{theorem}[Six-tuple threshold]\label{thm:six}
The smallest $|A|$ for which $\blp$ solves $\SAT(A)$ and none of the five
AHM families supplies polymorphisms of unbounded arity is six. The
displayed $K_5$ predicate attains this minimum and admits a
polynomial-time search algorithm over $\F_3$.
\end{theorem}

The number minimized here is the number of rows of the predicate matrix.
A clause may have arbitrarily many positions, so proving optimality requires
controlling matrices with five rows and any number of columns. For a
nonempty set $J$ of positions, call $A|_J$ an \emph{easy projection} if
it excludes the all-zero tuple and admits an AHM family in unbounded
arity. When $|J|\le5$ this is a finite test. After padding with zero
coordinates, the projected predicate must be contained, up to permutation,
in one of the 32 maximal tractable predicates of AHM.
\begin{theorem}[Five rows]\label{thm:sparse}
Suppose $|A|\le5$, with arbitrary clause arity. If $A$ has an easy projection
onto at most five positions, $\SAT(A)$ is solvable in polynomial time by
$\blp$. Otherwise $\SAT(A)$ is NP-hard and fails the $\blp$ criterion.
\end{theorem}

A projection witnesses tractability because keeping its positions
in every clause gives a formula strong enough to ensure all the
original disjunctions. To prove the converse, we first use linear algebra
to reduce the number of distinct columns. Among the predicates that
remain, five maximal sets of columns suffice. For each we find a
digraph whose loop identity is incompatible with the strong tuples.
This proves failure of $\blp$ directly. The smooth-digraph theorem of
Brakensiek, Guruswami, Kozik and Ren (BGKR)~\cite{BGKR} turns the same
obstruction into NP-hardness. The threshold for $\blp$ itself thus follows
from the finite tests and the polymorphism characterization of the algorithm.

The digraph test also applies when the bound is on the number of
\emph{columns}. At arity five, AHM had determined precisely which
predicates $\blp$ solves, but the complexity of 189 predicates outside that
list remained open~\cite[Section 6]{AHM}. Our second classification
settles those cases.
\begin{theorem}[Five columns]\label{thm:five}
All 189 remaining five-ary predicates in the AHM classification give
NP-hard decision problems. Up to coordinate permutations, this gives
$1\,290\,862$ polynomial-time cases and $17\,375\,761$ NP-hard cases.
\end{theorem}

Section~\ref{sec:six} gives the modular algorithm and the polymorphisms
that realize the six-tuple example. Section~\ref{sec:sparse} proves
optimality. Section~\ref{sec:five} applies the hardness method to the
five-ary table and derives the unpinned and promise-usefulness counts.
Our uses of BGKR refer to version~1 of their preprint.

\section{Six rows suffice}\label{sec:six}

Return to the predicate in the introduction. More generally take
$m=6r+5$ with $r\ge0$. The congruence $m\equiv2\pmod3$ lets us remove
zero-sum triples of vertex coefficients until just two remain. Taking $m$
odd also lets us test majority and parity on the $m$ vertex stars themselves.
Let $a_i$ be the incidence vector of the star of
vertex $i$ in $K_m$, and set
\[
          A_m=\{\one,a_1,\ldots,a_m\}\subseteq\OR_{\binom m2}.
\]
We start with the search algorithm. Its proof will also supply the
polymorphisms required by $\blp$.

\subsection{Why an affine solution contains a true literal}

Assign each instance variable a value in $\F_3$, interpreting negation as
$x\mapsto1-x$. For each clause introduce local coefficients
$q_*,q_1,\ldots,q_m$ and impose
\begin{equation}\label{eq:mod3}
 q_*+\sum_iq_i=1,\qquad x_{ij}=q_*+q_i+q_j\quad(1\le i<j\le m),
\end{equation}
where $x_{ij}$ denotes the literal on edge $ij$ of that clause.
The equations say that the tuple of literal values is an affine
combination of the strong tuples over $\F_3$. A strong Boolean assignment
extends to a solution by choosing its tuple with coefficient one in each
clause. We can therefore reject if Gaussian elimination finds the system
inconsistent.

Now fix any solution. Among five elements of $\F_3$ one can always choose
three summing to zero. If all three residues occur, choose one of each.
If at most two occur, one occurs at least three times. For $m=5$ apply
this observation to the five vertex coefficients of a clause. Removing
the zero-sum triple leaves two coefficients $q_i,q_j$ whose sum is the
sum of all five. For larger $m$ repeat the removal until two remain.
The mass equation in~\eqref{eq:mod3} gives $x_{ij}=1$. This is where the
complete graph enters: whichever pair survives, it indexes a literal of
the clause.

Keep each variable of value $0$ or $1$ and round variables of value $2$
arbitrarily to Boolean values. A literal that had value $1$ uses either
an unnegated variable of value $1$, a negated variable of value $0$, or a
constant. It stays true under every such rounding. Since we have found one
in each clause of the \emph{same} affine solution, this gives a global weak
assignment in polynomial time. The use of linear equations over a ring
belongs to the algorithmic framework of Brakensiek and Guruswami~\cite{BG}.
For $A_m$ the surviving edge is what makes rounding possible.

\subsection{From the search algorithm to polymorphisms}

The search algorithm settles tractability. To answer the question about
$\blp$, we must exhibit the symmetries that this algorithm requires.
An $n$-ary polymorphism of $\SAT(A)$ is an operation $f:\bits^n\to\bits$
with the following property. Take any $n$ tuples of $A$, with repetitions,
and apply $f$ separately at each of the $k$ positions. At least one of
the $k$ outputs must be $1$. Negations require $f(\bar x)=1-f(x)$
(\emph{foldedness}), and constants require $f(0^n)=0$ and $f(1^n)=1$
(\emph{idempotence}). Such operations are closed under permuting and
identifying inputs and adding unused inputs. An operation obtained by
these substitutions is called a \emph{minor}.

A block-symmetric operation depends only on the number of ones in each
of several specified blocks of inputs. Brakensiek, Guruswami, Wrochna and
\v{Z}ivn\'y~\cite[Theorem 5.1]{BGWZ} showed that $\blp$ solves the
decision problem exactly when, for every $t\ge1$, there is a polymorphism
with two symmetric blocks of sizes $t$ and $t+1$. Equivalently, it suffices
to have block-symmetric polymorphisms in which the smallest block is
arbitrarily large. In particular, symmetric polymorphisms of unbounded
arity suffice.

The five families in~\cite{AHM} are odd-arity majority $\Maj$, odd-arity
parity $\Par$, alternating threshold $\AT$, and the idempotized complements
of $\Maj$ and $\Par$. Alternating threshold has $t+1$ positive and $t$
negative inputs and returns $1$ when the positive sum exceeds the negative
sum. Idempotization sets the two constant inputs to their respective
constant values. To admit a family means to have its members in unbounded
arity. For these families this is equivalent to having the entire family:
each fixed member is a minor of all sufficiently large members
\cite[Sections 2.5 and 4.1]{AHM}.

The surviving edge suggests how to build a symmetric operation. An edge
whose weight is one modulo three should be accepted. To respect negation,
we must also decide what to do with the self-complementary residue two
when the arity is one modulo three. Looking at the parity of the weight
resolves that choice.

Specifically, take $n\equiv1\pmod6$ and put
\[
               g_n(x)=\one[\,|x|\bmod6\in\{1,4,5\}\,].
\]
The complementary weights pair the residues $(0,1),(2,5),(3,4)$, with
one selected in each pair. Thus $g_n$ is folded as well as idempotent.
Given $n$ strong tuples, use their multiplicities modulo three as the
coefficients in~\eqref{eq:mod3}. They have total one, so some edge has
weight $1\bmod3$. Both residues $1$ and $4$ modulo six are selected,
hence that edge survives $g_n$. The operations $g_n$ are symmetric and
have unbounded arity. The characterization in~\cite{BGWZ} now gives the
$\blp$ assertion independently of the search algorithm.

It remains to check whether one of the five known families could also
explain this tractability. In each line below, apply the indicated
operation to the listed strong tuples. At every edge it outputs zero.
The argument uses only that each edge has two endpoints.
\begin{itemize}
\item For $\Maj_m$ and $\Par_m$ use all $m$ stars once. Each edge has
weight two, both even and strictly below half of $m$.
\item For $\AT_5$ put three distinct stars in the positive block and two
copies of $\one$ in the negative block. The positive count is at most two
and the negative count equals two.
\item For idempotized negated majority use four copies of $\one$ and three
distinct stars. Each weight lies between four and six. The seven inputs at
an edge are nonconstant and their majority is one.
\item For idempotized negated parity use one copy of $\one$ and two copies
of each of three distinct stars. Each edge has weight one, three, or five.
Again the input at the edge is nonconstant and its parity is one.
\end{itemize}
By the minor property of the five families, one failed member in each line
excludes all sufficiently large members of that family. For $m=5$ this
gives the desired six-tuple example.

The same example works when clauses have no constants. Since $\one\in A_5$,
applying any polymorphism $f$ to $n$ copies of $\one$ must satisfy the weak
disjunction. Every output coordinate is $f(1^n)$, so $f(1^n)=1$.
Foldedness then gives $f(0^n)=0$. Thus the pinned and unpinned promise
problems for $A_5$ have the same polymorphisms. The five exclusions carry
over, and $\neg\Maj_n$ and $\neg\Par_n$ are also excluded since both
take value zero on $1^n$.

\section{Five rows and arbitrarily many columns}\label{sec:sparse}

The construction gives an upper bound of six on the number of accepting
tuples needed to escape the five families. To prove the matching lower
bound, let $m=|A|\le5$ and allow the clause arity to be arbitrarily large. View the rows of the predicate
matrix as a numbered list of strong tuples. A column is then determined by
a subset of $[m]$, its \emph{support}. For example, two columns with the
same support always agree on a strong tuple. We may keep just one: dropping
the other literal in each clause preserves strong satisfiability in the
forward direction, and any assignment satisfying the shorter disjunction
also satisfies the longer one. In the reverse reduction repeat the retained
literal. An all-zero column can be removed and restored by the constant
zero in the same way. These operations also preserve the polymorphisms,
by idempotence and the equality of the two output coordinates at repeated
columns.

There is a useful direction to remember for deleting \emph{arbitrary}
columns. If the projected predicate $A|_J$ excludes zero, then
\begin{equation}\label{eq:project}
 \SAT(A)\ \le_{\mathrm P}\ \SAT(A|_J).
\end{equation}
Indeed, keep just the literals in $J$. A strong assignment still satisfies
the projected promise, and a weak solution of the shorter formula
satisfies the original formula. A polymorphism of the projected
predicate likewise preserves the long disjunction, since it produces a
one already inside $J$. Thus easiness of a short projection proves
easiness of a long clause. In the other direction, hardness of a long
clause can prove hardness of several shorter projections at once.

\subsection{Finding a short tractable projection}

Let $M$ be the $m$-by-$k$ matrix of strong tuples. Suppose first that
$Mu=\one$ is consistent over $\F_2$. Express $\one$ in a basis of the
column space using at most $m$ columns. On those columns a fixed linear
form takes the value one on every strong tuple. The projected disjunction
can be solved by imposing the corresponding equation modulo two in each
clause. The full odd parity family also preserves this projection, since
an odd sum of strong tuples still has linear form one. This gives an
easy projection onto at most five columns when $m\le5$.

Another short projection occurs when two column supports cover $[m]$.
The disjunction on just those positions is strongly guaranteed and gives
a 2-SAT instance. It admits every odd majority: if both columns output
zero, together they contain fewer ones than the number of input tuples,
though each input contributes at least one. One column covering $[m]$
works as well.

Suppose both tests fail. Linear duality over $\F_2$ gives a set $H$ of
an odd number of rows summing to zero: a vector in the left kernel of
$M$ has odd inner product with $\one$. A single row cannot be zero.
For $m\le5$, only $|H|=3$ or $5$ is possible. Every column support $S$
now satisfies
\[
                     |S\cap H|\equiv0\pmod2.
\]
This eliminates half of all possible columns. After deletion of zero and
duplicate columns there are at most $2^{m-1}-1\le15$ positions, independent
of the original arity. If at most five positions remain, the original AHM tables already classify
the predicate: all their unresolved five-column predicates have at least
six rows. We now treat the remaining matrices with more than five columns.
The key is a common way of certifying that a small predicate is hard.

\subsection{A finite test from digraph colouring}\label{sec:loop}

Let $D=(V,E)$ be a finite loopless digraph, and let $s,t:E\to V$ give the
tail and head of an arc. A Boolean labelling $\alpha$ of its vertices induces
two words on its arcs, $\alpha\circ s$ and $\alpha\circ t$. Say that an
operation $f$ on $|E|$ inputs satisfies the \emph{loop identity of $D$} if
\begin{equation}\label{eq:loop}
 f(\alpha\circ s)=f(\alpha\circ t)\qquad(\alpha:V\to\bits).
\end{equation}
We need digraphs in which every vertex has an incoming and an outgoing arc
(smoothness). In a weakly connected digraph the algebraic length is the
gcd of the signed lengths of closed walks, counting a forward traversal as
$+1$ and a backward traversal as $-1$.

\begin{lemma}\label{lem:loop}
Suppose $D$ is smooth, weakly connected, and has algebraic length one.
If no polymorphism of $\SAT(A)$ satisfies~\eqref{eq:loop}, then $\SAT(A)$
is NP-hard.
\end{lemma}

\begin{proof}
We give the reduction to specify what the finite test certifies. It is the
free-structure construction of Barto, Bul\'in, Krokhin and Opr\v{s}al
\cite{BBKO} specialized to the two endpoint maps. Let
$q=2^{2^{|V|}}$, the number of Boolean tables on $\bits^V$.
The loopless complete symmetric digraph $K_q$ admits a homomorphism
from $D$ by assigning distinct colours to its vertices. It has no directed
closed walk of length one. Thus $\PCSP(D,K_q)$ is NP-hard by
\cite[Theorem 2.5]{BGKR}.

Given an input digraph $X$, attach a table $g_v:\bits^V\to\bits$ to each
vertex $v$ and a table $f_e:\bits^E\to\bits$ to each arc $e=(v,w)$.
Their entries are Boolean variables. Encode foldedness by using opposite
literals for complementary entries of $f_e$, and pin its constant inputs.
Identify the two endpoint tables with minors of the arc table by imposing
\[
 g_v(\alpha)=f_e(\alpha\circ s),\qquad
 g_w(\alpha)=f_e(\alpha\circ t)\qquad(\alpha:V\to\bits).
\]
To make these substitutions across all of $X$, form an undirected graph on
the literals, including the constants $0,1$. For each required equality
$L=L'$, join $L$ to $L'$ and $\neg L$ to $\neg L'$. Compute the connected
components in linear time. If one contains both $0$ and $1$, or a literal
and its complement, output a single all-zero clause. Otherwise the
components come in complementary pairs. Use the constants for the pair
containing $0,1$, and opposite literals of one fresh variable for each
other pair.
Finally take any $k$-by-$|E|$ matrix whose columns belong to $A$.
For its rows $r_1,\ldots,r_k$ put a clause on
$f_e(r_1),\ldots,f_e(r_k)$ using these representatives. Since $D$ and $A$
are fixed, the number of equalities and clauses per input arc is bounded
by a constant, and the entire reduction takes linear time in the size of $X$.

For a strong input $h:X\to D$, assign $g_v(\alpha)=\alpha(h(v))$ and
let $f_e$ project to the arc $(h(v),h(w))$. Every clause then reads one
of its own matrix columns, so it is strongly satisfied. Conversely, in a
weak solution every $f_e$ is a polymorphism. If $g_v=g_w$ on an arc,
then $f_e$ satisfies~\eqref{eq:loop}, contrary to hypothesis. The tables
$g_v$ themselves therefore give a proper $q$-colouring of $X$.
\end{proof}

The certificate for this lemma consists of matrices. For each word
$z\in\bits^E$ write $L_z$ for the literal representing $f(z)$.
Identify literals as in~\eqref{eq:loop}, set $L_{\bar z}=\neg L_z$
and $L_{\zero}=0$. A legal matrix with rows $r_1,\ldots,r_k$ contributes
the clause $\bigvee_j L_{r_j}$. If a selected list of such clauses is
unsatisfiable, every candidate for~\eqref{eq:loop} fails on a matrix in
the list. This is also why a certificate found for $A$ works for every
larger strong predicate of the same arity.

\subsection{The five obstructions}

We use the loop identity to finish the enumeration left by the linear
test. One graph can serve several matrices because the deletion of columns
in~\eqref{eq:project} preserves the direction of the reduction.

Number the rows from $0$ to $m-1$ for the enumeration, and encode a column
$S$ by $\sum_{i\in S}2^i$. Permute the rows so that $H$ is the first
three or five. Enumerate subsets of the at most 15 nonzero allowed
columns, keeping those of size at least six. Discard a set if two columns
cover all rows, if any row is zero or two rows coincide, or if a five-column
projection lies below one of the 32 tractable maxima of AHM and excludes
zero. It suffices to inspect projections of size exactly five: any easy
shorter projection extends to one on five columns by~\eqref{eq:project}
and the polymorphism observation following it.

Up to row permutations this leaves 13 column sets, all with five rows.
Every one is contained, after a row permutation, in a set in
Table~\ref{tab:sparse}. Because the sets in the table are \emph{maximal},
\eqref{eq:project} transfers their hardness to all 13 cases.
In the table $\Theta(c,a,b)$ consists of two internally disjoint paths
from $u$ to $v$ of lengths $a$ and $b$, and a return path of length $c$
with fresh interior vertices. The last column counts the legal matrices
whose clauses refute its loop identity.
\begin{table}[htbp]
\centering
\caption{Maximal column sets outside the easy projection test.}\label{tab:sparse}
\begin{tabular}{lccr}
\toprule
Column supports & Digraph & Cycle lengths & Matrices\\ \midrule
$1,2,3,12,13,14,20$ & $\Theta(3,1,6)$ & $4,9$ & 6\\
$1,2,3,12,13,20,21$ & $\Theta(3,1,4)$ & $4,7$ & 3\\
$1,2,3,13,21,25$    & $\Theta(2,2,7)$ & $4,9$ & 2\,602\\
$1,3,12,13,21,25$   & $\Theta(3,1,6)$ & $4,9$ & 19\\
$1,6,7,10,12,22$    & $\Theta(3,1,4)$ & $4,7$ & 14\\
\bottomrule
\end{tabular}
\end{table}

For a complete small example take the second row. Order the eight arcs of
its graph as
\[
 12,\ 23,\ 30,\ 01,\ 04,\ 45,\ 56,\ 61,
\]
where $ij$ means $i\to j$. Encode a word by putting its first bit in the
units place. With this convention the five allowed seven-bit columns of
a test matrix are the words $85,6,120,24,96$, obtained by transposing the
listed supports. Each line below gives the seven \emph{rows} of one test
matrix, followed by its clause after identifications.
\[
\begin{array}{rrrrrrr@{\qquad}l}
0&0&0&189&189&222&222 & p\\
0&66&66&156&156&57&57 & \neg p\lor q\\
0&152&152&99&99&68&68 & \neg p\lor\neg q
\end{array}
\]
For example, the arc words $189$ and $222$ are the tail and head readings
of the vertex labelling with ones at $0,1,3,4,6$, so their common
value is $p$. The word $66$ is the complement of $189$. Using
\eqref{eq:loop} in the same way identifies $156$ and $57$, with common
value $q$. In the last line $152$ is the head reading paired with
$33=\overline{222}$, and $68$ is paired with $152$. Also
$99=\overline{156}$. Hence the last line conflicts with the first two. Each bit
position in each line reads one of the five allowed columns, so these are
legitimate tests on a polymorphism. The other four rows of
Table~\ref{tab:sparse} use exactly this calculation on larger lists.
Lemma~\ref{lem:loop} gives NP-hardness.

For the sharp threshold we also need the specific conclusion that $\blp$
fails on this branch. Each displayed graph has directed cycles of coprime
lengths $\ell_1,\ell_2$. For sufficiently large $t$, both $t$ and $t+1$
are nonnegative integer combinations of $\ell_1,\ell_2$. In a putative
$(t,t+1)$-block polymorphism, fill the first block with arc arguments
taken around the two cycles with the multiplicities giving $t$. Do the
same independently in the second block with total $t+1$. In either
block, each vertex occurs as a head as often as it occurs as a tail.
Consequently each block sees the same number of ones under both readings
of any $\alpha$, and the resulting minor satisfies~\eqref{eq:loop}.
The certificate excludes it. This obstruction passes to shorter column
sets because any polymorphism on the shorter set works on the longer one.
For cores with at most five columns, the corresponding failures of
$\blp$ were checked by AHM~\cite[Appendix A.1]{AHM}.
Together with the easy projection argument, this completes the proof of
Theorem~\ref{thm:sparse}. In particular, whenever $\blp$ succeeds on at
most five tuples, the full predicate inherits an AHM family from its easy
projection. This proves the minimality assertion of
Theorem~\ref{thm:six}.

\section{Completing the five-ary classification}\label{sec:five}

The projection theorem allowed arbitrary clause arity but at most five
strong tuples. We now fix five positions and allow any number of strong
tuples. The loop obstruction of Section~\ref{sec:loop} still applies, and
it is particularly useful when a predicate admits non-unate operations.

\subsection{Three sources of hardness}

The five-ary input to our classification is small enough to specify
precisely. Order predicates by inclusion up to coordinate permutation.
Hardness passes upwards in this order: enlarging $A$ preserves strong YES
assignments and leaves the weak clauses unchanged. AHM give the 25 minimal
and 19 maximal elements of their unresolved region~\cite[Appendix B.2]{AHM}.
Taking the intervals between them and identifying permutations recovers
their 189 cases. Table~\ref{tab:189} separates the three arguments according
to which property of the predicate supplies the reduction.
\begin{table}[htbp]
\centering
\caption{The open entries in the five-ary AHM table.}\label{tab:189}
\begin{tabular}{lr}
\toprule
Hardness argument & Predicates\\ \midrule
All polymorphisms unate, with a missing block size & 135\\
A cyclic predicate and two opposite clauses & 1\\
A smooth digraph and a failed loop identity & 53\\ \midrule
Total & 189\\ \bottomrule
\end{tabular}
\end{table}

An operation is \emph{unate} if it is monotone in each coordinate in a fixed
direction, which may differ between coordinates. BGKR's Theorem~2.6 states
that for Boolean templates whose polymorphisms are all unate, failure of
the two-block criterion implies NP-hardness. To apply it we have to check
unateness in \emph{every} arity. If an input increases the output in one
context and decreases it in another, group the remaining inputs by their
pair of values in the two contexts. There are four possible pairs.
Identifying each group produces a five-ary minor exhibiting the same
failure~\cite[Appendix A.4]{AHM}. Thus a finite test suffices. It establishes
unateness for 135 predicates. Appendix~\ref{app:finite} gives the test and
the missing block sizes. For example, predicate 23 in the minimal list
of AHM admits a $(7,8)$-block polymorphism and lacks an $(8,9)$ one.

One further predicate has a short direct reduction. Let $C$ consist of
the rotations of $11000$ and of their complements. BGKR's Corollary~2.12
gives hardness of $\PCSP(C,\mathrm{NAE}_5)$, where $\mathrm{NAE}_5$
accepts precisely the nonconstant Boolean tuples. Replace a constraint on
$x=(x_1,\ldots,x_5)$ by two clauses, on $x$ and on $\bar x$. A strong
assignment satisfies both because $C$ is closed under complementation.
Their disjunction requirements together enforce $\mathrm{NAE}_5(x)$.
This proves hardness for $\SAT(C)$.

The remaining 53 predicates admit non-unate polymorphisms. For these we
apply Lemma~\ref{lem:loop}.
We obtain 24 certified predicates whose upward closure covers the remaining
53 classes. Table~\ref{tab:bases} gives the predicate and digraph for each.
For example, the predicate
\[
 \{00101,00110,00111,01011,01100,10000\}
\]
has a non-unate five-ary polymorphism. Take two paths of lengths one and
four from $u$ to $v$ and a common return path of length three. The cycles
of lengths four and seven ensure algebraic length one. Fifteen matrices
on this graph suffice to contradict~\eqref{eq:loop}. A more demanding
case is predicate 16 of AHM: here our graph has cycles of lengths eight
and thirteen and the certificate uses $19\,588$ matrices. The same
criterion handles both sizes.

How does one find these matrices? We search first among arc words read
from vertex labellings. On a large graph we can restrict the search further.
Read the heads of one labelling as the tails of a second one, and continue
for several steps. Equation~\eqref{eq:loop} forces all the resulting words
to have the same output. A single candidate value can therefore be tested
against several possible rows in a matrix. On the largest graph, which has
33 arcs, eight independent bits suffice to specify a labelling in this
search. Whenever a tentative assignment of outputs fails, the offending
matrix is exactly the next clause to add. Appendix~\ref{app:finite} gives
the parameters and the complete test.

The 135 unate
cases, the cyclic case and these 53 applications of
Lemma~\ref{lem:loop} prove Theorem~\ref{thm:five}.

\subsection{Two consequences of the classification}\label{sec:cor}

The table also determines the answers to two finite classification problems
considered by AHM. We give the reductions because the meaning of an
equivalence class changes when constants are removed.

First allow negated literals but no constants, writing $\SAT_0(A)$ for the
resulting problem. If $\one\in A$, an extra clause consisting entirely of
$\neg z$ pins a fresh variable $z$ to zero, even in a weak solution.
This gives the pinned classification. Otherwise both $A$ and
$\bar A=\{\bar a:a\in A\}$ exclude $\zero$. A strong solution for $A$ can
be complemented to give a strong solution for $\bar A$ on the same
unpinned instance. Hence a decision algorithm for either pinned problem
solves the unpinned problem: a weak NO instance is unsatisfiable as a CNF
formula in either interpretation.

If both pinned problems are hard, reduce the same 3-SAT input to two pinned
instances on disjoint variables, $I_0$ for $A$ and $I_1$ for $\bar A$.
Make a single unpinned $A$-instance by keeping the ordinary literals in
both and replacing each constant $c$ in $I_j$ by $z\oplus c\oplus j$,
using one fresh Boolean variable $z$. For a YES input take $z=0$, use
the strong solution in $I_0$ and complement the strong solution in $I_1$.
For any weak solution, the clauses in the copy with $j=z$ have all their
constants restored. This copy gives a weak solution to its pinned instance,
which is impossible for a NO input. Consequently, up to permutations and
the complementary pairing when $\one\notin A$, the unpinned five-ary
table has $1\,253\,003$ polynomial-time cases and $12\,750\,600$ NP-hard
cases.

Second, $A$ is \emph{promise-useful} if some fixed relaxation
$A\subseteq B\subsetneq\bits^k$ gives a tractable problem. AHM's
translation argument~\cite[Lemma 3.2]{AHM} reduces the choice of $B$ to a
finite list. Any $b\notin B$ can be excluded on its own. Flipping the
positions where $b$ is one turns this weaker target into $\OR_k$ and
the source into $A\oplus b$. Conversely, each tractable translate with
$b\notin A$ supplies a proper relaxation. Testing all such translates in
the five-ary table yields $156\,135$ useful classes and $1\,072\,021$
useless classes, assuming $\mathrm P\ne\mathrm{NP}$. Here the equivalence
is under coordinate permutations and bit flips. The unpinned count is the
same: pairing the two orientations only pairs translates already included
in the test (and when $\one$ is present we can pin directly).

The two parameters leave different questions at the boundary. Six is the
exact threshold for the number of rows. For the number of columns the
five-ary classification gives a lower bound of six and the $K_5$
construction gives an upper bound of ten. Which is the smallest clause
arity at which $\blp$ succeeds outside the five families?

\appendix
\section{Finite calculations}\label{app:finite}

This appendix gives the inputs and tests for the two enumerations. Digraphs
are specified up to isomorphism and predicates up to coordinate permutation.
The accompanying source archive includes the verifier \texttt{anc/verify.py},
the three AHM boundary lists in \texttt{anc/data/ahm-bounds.json}, and all 29
matrix certificates under \texttt{anc/data/certificates/}. To reproduce the
finite counts and check each obstruction, follow \texttt{anc/README.txt}. The
parameters below also specify how to regenerate the matrix clauses.

\subsection{The five-ary cases}

Interpret a five-bit word $a$ as an integer $b(a)$ and encode a predicate by
$\sum_{a\in A}2^{b(a)}$. Write $r(A)$ for the least such integer over all
coordinate permutations. Starting with each maximal unknown from
\cite[Appendix B.2]{AHM}, take the union of each compatible permuted minimal
unknown with every subset of the difference between them. Retain distinct
values of $r(A)$. To test for a non-unate polymorphism, the grouping
argument in Section~\ref{sec:five} prescribes four values of a five-ary
table. Order the four context groups by $00,01,10,11$. Including the
distinguished coordinate in front gives
\[
 f(00011)=0,\quad f(10011)=1,\quad f(00101)=1,\quad f(10101)=0 .
\]
These fix four distinct complementary pairs. Of the sixteen pairs
$\{x,\bar x\}$, one further pair is fixed by idempotence, leaving $2^{11}$
tables. For each $A$, discard a table if some five columns from $A$ give
five output zeros. Exactly 135 predicates admit no surviving table.

For these 135 one can recover a failed block size without SAT search.
After reversing the orientation of either block if necessary, a unate
$(t,t+1)$-block table increases in each weight. This follows because a
permutation within a block interchanges any two coordinates, hence all
essential coordinates in it have the same direction. For weight $i$ in
the first block, write $h_i$ for the least second weight giving a one,
using $t+2$ if none does. Enumerate
\[
  t+2\ge h_0\ge\cdots\ge h_t\ge0,\qquad h_i+h_{t-i}=t+2 .
\]
The second condition expresses foldedness. Undo each of the four block
orientations, retaining the resulting grids $F$ with $F(0,0)=0$. Write
$sA$ for all coordinatewise sums of $s$ tuples of $A$ in the integers.
A grid survives precisely when
\[
 \forall u\in tA,\ v\in(t+1)A,\qquad
             \bigvee_{j=1}^5 F(u_j,v_j)=1 .
\]
It suffices to apply this test to the 11 minimal predicates in the
135-class set. Each larger predicate imposes at least the constraints of
the smaller predicate it contains. The first $t$ at which no grid survives
is listed in Table~\ref{tab:unate}.
\begin{table}[htbp]
\centering
\caption{First missing block sizes among the minimal unate cases.}\label{tab:unate}
\begin{tabular}{cl}
\toprule
$t$ & Minimal representatives $r(A)$\\ \midrule
3 & $72384$\\
4 & $71304,\ 136896,\ 398984$\\
6 & $202912,\ 406656,\ 1447968$\\
7 & $201800$\\
8 & $399520,\ 1448064,\ 18374664$\\ \bottomrule
\end{tabular}
\end{table}

The cyclic representative is $38695488$. For the other 53, the containment
test is as follows. Decode each integer in Table~\ref{tab:bases} into a set
of five-bit words and take its 120 coordinate permutations. Each of the 53
predicates contains at least one of the resulting sets.

\begin{table}[htbp]
\centering
\caption{The 24 five-ary predicates with a certified digraph obstruction.
$P$ consists of two internally disjoint paths of lengths three and four
from $u$ to $v$, with reverse arcs added to the first and last arcs of the
shorter path. The last column gives the number of vertex layers in the
matrix search.}\label{tab:bases}
\begin{tabular}{l>{\raggedright\arraybackslash}p{0.54\linewidth}r}
\toprule
Digraph & Predicate representatives $r(A)$ & Layers\\ \midrule
$P$ & $18506816,\ 19417312,\ 36459136$ & 1\\
$\Theta(2,2,7)$ & $464512$ & 1\\
$\Theta(3,1,4)$ & $71904,\ 75976,\ 603264,\ 730240$ & 1\\
$\Theta(3,1,6)$ & $92296,\ 219264,\ 485504,\ 726656,\ 747648,$
 $923264,\ 1584768,\ 1715328,\ 1729664$ & 1\\
$\Theta(3,2,5)$ & $397960,\ 406592,\ 465024$ & 1\\
$\Theta(5,3,8)$ & $223360,\ 407680$ & 6\\
$\Theta(11,6,16)$ & $923776$ & 25\\
$\Theta(19,2,7)$ & $202368$ & 18\\
\bottomrule
\end{tabular}
\end{table}
In the graph $P$ of Table~\ref{tab:bases}, the two reverse arcs give $u$
an incoming arc and $v$ an outgoing arc, so the graph is smooth. Going
along the long path and backwards along the short one gives a closed walk
of algebraic length one. For each theta graph in
Tables~\ref{tab:sparse} and~\ref{tab:bases},
the two cycle lengths $c+a$ and $c+b$ are coprime.

\subsection{Generating and checking the matrix clauses}

For a small graph start with all words of the form $\alpha\circ s$ or
$\alpha\circ t$. A legal matrix can use any of these words independently
in each row, subject to the single condition that each column belongs to
$A$. For the larger graphs even this list of row candidates is
inconveniently long. We use the following restriction. It leaves at most
ten independent bits per row in all our calculations.

Take $h$ copies of $V$, where $h$ is the layer count in
Table~\ref{tab:bases} (use $h=1$ for Table~\ref{tab:sparse}).
For each arc $u\to v$ identify $(v,i)$ with $(u,i+1)$ for
$0\le i<h-1$, and let $\lambda_i:V\to R$ send a vertex to its class in
layer $i$. There are $h+1$ maps from arcs to classes:
\[
 \pi_i=\lambda_i\circ s\quad(0\le i<h),\qquad
 \pi_h=\lambda_{h-1}\circ t .
\]
For any cut $x:R\to\bits$, all words $x\circ\pi_i$ have the same
$f$-value under~\eqref{eq:loop}. Indeed each step reads the tails and then
the heads of one vertex labelling, and the identifications make each head
reading the next tail reading. For the graphs with $h=6,25,18$ the numbers
of classes are $10,8,10$, respectively. This gives a way to index row
values by cuts even when the original graph has as many as 33 arcs.

Here is a finite procedure for regenerating the obstructions. It specifies
both the set of admissible matrices and the Boolean formula to be tested.
\begin{enumerate}
\item Form $W=\{x\circ\pi_i:x\in\bits^R,\ 0\le i\le h\}$. For each
$w\in W$ compute its class under the endpoint equalities~\eqref{eq:loop}.
To follow an equality forward, check whether $w$ is constant on arcs with
the same tail. If so it determines a unique vertex labelling (every
vertex is a tail), hence a unique head reading. The reverse step exchanges
heads and tails. Close under both steps, including intermediate words
outside $W$.
\item Assign one Boolean variable to each complementary pair of classes,
so the two classes give opposite literals. A class containing its own
complement is already a contradiction. Pin the all-zero word to zero.
For every $(r_1,\ldots,r_k)\in W^k$ whose columns lie in $A$, require the
clause $L_{r_1}\lor\cdots\lor L_{r_k}$.
\item Generate clauses as needed. Given a satisfying assignment to the
clauses so far, seek $k$ rows on which it predicts zero and whose columns
belong to $A$. For each row the search variables are the $|R|$ cut bits
and a choice of one of the $h+1$ maps. The cut fixes its literal, and the
map fixes its bit on each arc. For each arc impose membership of the
resulting $k$ bits in $A$. This is a Boolean satisfiability problem. A
witness supplies a clause falsified by the current assignment, so
adding it eliminates that assignment. If there is no witness, the
assignment satisfies the formula of step 2.
\end{enumerate}
For every predicate--graph pair displayed, the formula of step 2 is
unsatisfiable. The last step is a way to find a sufficient subset of its
clauses. To check such a subset one only needs to transpose every listed
matrix, test column membership, perform the identifications of step 1 and
check the resulting clauses for unsatisfiability. The choice and order of
the matrices have no bearing on the full finite test.

\subsection{Enumerating the column sets}

For completeness the following pseudocode specifies the enumeration
leading to Table~\ref{tab:sparse}. Write $\mathcal E$ for the coordinate
permutations of the 32 maximal easy predicates in~\cite[Appendix B.1]{AHM}.
For a set of column masks, the associated row words are obtained by taking
the same bit position from every mask, keeping columns in increasing order.
\begin{quote}\small
For $m=3,4,5$ and odd $d$ with $3\le d\le m$, set
$H=\{0,\ldots,d-1\}$. Form the collection of nonempty $S\subseteq
\{0,\ldots,m-1\}$ with $|S\cap H|$ even.\\[3pt]
For each subcollection $C$ of at least six columns, skip $C$ if two
columns cover the rows, if a row word is zero, or if two row words agree.\\[3pt]
For each five-element $J\subseteq C$, form the set of projected row
words. Discard $C$ if this set excludes zero and is contained in a
member of $\mathcal E$.\\[3pt]
For each surviving $C$ store the lexicographically least sorted list of
column masks obtained by permuting the $m$ rows. Keep inclusion-maximal
lists up to row permutations.
\end{quote}
The output before the last maximality test has 13 distinct lists for $m=5$
and none for $m=3,4$. The five maximal lists are those displayed in
Table~\ref{tab:sparse}. The cases $m=1,2$ were already disposed of by the
binary linear test, since distinct nonzero rows have no odd dependence.


\begin{thebibliography}{9}

\bibitem{AHM}
P.~Austrin, J.~H{\aa}stad and B.~Martinsson.
\emph{On the usefulness of promises}.
Proceedings of SODA 2026, 6332--6378.
Section and table references use
\href{https://arxiv.org/abs/2511.21450v1}{arXiv:2511.21450v1}.

\bibitem{BBKO}
L.~Barto, J.~Bul\'in, A.~Krokhin and J.~Opr\v{s}al.
\emph{Algebraic approach to promise constraint satisfaction}.
J.~ACM 68 (2021), article 28.
\href{https://doi.org/10.1145/3457606}{doi:10.1145/3457606}.

\bibitem{BG}
J.~Brakensiek and V.~Guruswami.
\emph{An algorithmic blend of LPs and ring equations for promise CSPs}.
\href{https://arxiv.org/abs/1807.05194}{arXiv:1807.05194}, 2018.

\bibitem{BGKR}
J.~Brakensiek, V.~Guruswami, M.~Kozik and X.~Ren.
\emph{Approximate coloring is a promise CSP}.
\href{https://hexagonmath.org/2611.01095v1}{Hexagon 2611.01095v1},
November 2026.

\bibitem{BGWZ}
J.~Brakensiek, V.~Guruswami, M.~Wrochna and S.~\v{Z}ivn\'y.
\emph{The power of the combined basic LP and affine relaxation for promise CSPs}.
SIAM J.~Comput. 49 (2020), 1232--1248.
\href{https://doi.org/10.1137/20M1312745}{doi:10.1137/20M1312745}.

\end{thebibliography}
\end{document}